\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{url}
\hypersetup{pdftitle={Sharp ideal-flag bounds for a family of Greene shapes},pdfauthor={Robert Barritz}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\title{Sharp ideal-flag bounds for a family of Greene shapes}
\author{Robert Barritz\\{\small Prepared with substantive AI assistance}}
\date{\small Preprint $\cdot$ Version 1 $\cdot$ 22 November 2026}
\begin{document}
\maketitle
\begin{abstract}
How many ranks of the order-ideal lattice suffice to recognize a poset?
In a computer-assisted study of Greene shape $(h,2,2,1^4)$ we determine the least depth of flag counts that distinguishes all isomorphism classes. It is three at height three and four at heights four through seven. Exact evaluations of the weak $P$-partition generating function separate the classes at heights four through seven. At height three we resolve the final two pairs by counting flags directly. A pair of twelve-element orders shows that three ranks are insufficient at every height at least four.
\end{abstract}
\noindent\textbf{Assurance status.} These are provisional computational results. Two implementations checked the height-seven enumeration and the weighted counts used in the comparison. These programs share their core inventory, symmetry groups, allowed attachment types, width inequalities and partition of the search. One external AI review reports a separate complete count using its own inventory and partial checks of the weighted comparison. A second AI review reports reproducing the complete height-three comparison, the height-seven core inventory and all final survivor values and shapes. Neither external review repeated both early height-seven comparisons in full. The coverage argument and its correspondence to the programs still require independent mathematical verification before the full result can be treated as established. No qualified human mathematical examination is documented.
\section{How many ranks are needed?}
Let $P$ be a finite poset on $n$ elements. An order ideal contains every predecessor of each of its elements. For $S=\{s_1<\cdots<s_j\}\subseteq\{1,\ldots,n-1\}$, let $f_S(P)$ count strictly nested order ideals with successive sizes $s_1,\ldots,s_j$. The empty and full ideals are implicit, and $f_{\varnothing}=1$. The depth of the flag is $j$.
For $i\ge1$ let $c_i(P)$ be the largest size of a union of $i$ chains, with $c_0=0$. The positive successive differences of these numbers form the Greene shape \cite{Greene}. Fix $\lambda_h=(h,2,2,1^4)$, so $n=h+8$.
Write $d(h)$ for the least $t$ such that equality of all $f_S$ with $|S|\le t$ implies isomorphism for two orders of shape $\lambda_h$. Set $d(h)=\infty$ if even the full flag vector fails to distinguish them.
\begin{theorem}[Computational candidate]\label{thm:main}
For finite posets of shape $\lambda_h$,
\[
d(3)=3,\qquad d(4)=d(5)=d(6)=d(7)=4 .
\]
For every integer $h\ge4$ there are nonisomorphic posets of shape $\lambda_h$ agreeing at every flag of depth at most three.
\end{theorem}
Liu and Weselcouch identify shapes $(h,2,2,1^k)$ as the family left over by their results on uniqueness of the natural $P$-partition enumerator \cite[\S5]{LW}. A provisional companion construction gives collisions for $k\ge5$ \cite{collision}. Earlier computational candidate papers by the author give the fixed-height uniqueness cutoffs through height six \cite{h3,h4,h5,h6}. Here we keep $k=4$ and determine how far the enumerator can be truncated. The height-seven exclusion is new within the literature examined. The height-three upper bound uses the surviving pairs of its own census. Monotonicity transfers the height-seven upper bound to heights four through six, where the companion computations also give direct checks. The lower bound uses a single obstruction and its ordinal sums.
\section{From evaluations to ideal flags}
Use a natural labeling, so $K_P$ counts weakly order-preserving maps. For positive integers $a_1,\ldots,a_m$ let $E_a(P)=K_P(a_1,\ldots,a_m,0,\ldots)$. A map with nonempty fibres of sizes $\alpha_1,\ldots,\alpha_\ell$ on specified colors $i_1<\cdots<i_\ell$ gives a flag by taking cumulative unions of fibres. Conversely a flag with those successive increments uniquely specifies the map. These counts form the flag $f$-vector of the distributive lattice $J(P)$. In the classical quasisymmetric expansion \cite{Gessel,Stanley}, with $S(\alpha)$ the proper partial sums of $\alpha$, this gives
\[
 E_a(P)=\sum_{\substack{\alpha\models n\\\ell(\alpha)\le m}} f_{S(\alpha)}(P)
 \sum_{1\le i_1<\cdots<i_{\ell(\alpha)}\le m}
   a_{i_1}^{\alpha_1}\cdots a_{i_{\ell(\alpha)}}^{\alpha_{\ell(\alpha)}} .
\]
For example, with two colors the maps using both contribute
$\sum_{s=1}^{n-1} f_{\{s\}}a_1^sa_2^{n-s}$. Consequently a difference at one $m$-color evaluation implies a difference at a flag of depth at most $m-1$. Several such evaluations may be used jointly. A coincidence at a particular evaluation always requires further comparison.
\section{The lower bounds and their lift}

Number the vertices starting at zero in a linear extension. We specify an
order by its list of strict predecessor masks, so that bit \(u\) in entry
\(v\) means \(u<v\) in the order. The following two lists give a pair of
height three:
\[
\begin{array}{rrrrrrrrrrr}
0&0&0&0&1&7&23&25&0&0&0\\
0&0&0&0&1&7&25&27&0&0&0 .
\end{array}
\]
Both have shape \((3,2,2,1^4)\). Their flag counts agree at each of the
\(1+10+\binom{10}{2}=56\) choices of at most two internal ranks. For
the three ranks \((1,4,6)\) the counts are \(1400\) and \(1399\).
Thus two ranks do not distinguish this pair.

For height four use the following pair, of shape \((4,2,2,1^4)\):
\[
\begin{array}{rrrrrrrrrrrr}
0&0&0&3&1&6&3&4&6&15&15&1999\\
0&0&0&3&3&4&1&6&6&15&15&1999 .
\end{array}
\]
All \(1+11+\binom{11}{2}+\binom{11}{3}=232\) flag counts through three
ranks agree. At ranks \((2,4,6,10)\) the counts are \(1581\) and \(1583\).
In both examples the unequal counts prove nonisomorphism.

These small calculations can be checked directly. Enumerate vertex
subsets and retain a subset \(J\) as an ideal when it contains the
predecessor mask of every vertex in \(J\). Starting with weight one at
the empty ideal, assign each ideal \(J\) of the next selected rank the
sum of the weights of the preceding ideals contained in \(J\). Summing
the final weights counts the desired flags. To verify the shape,
compute the width of each vertex subset \(U\) as the largest size
of an antichain contained in it. By Dilworth's theorem, the maximum
size of \(U\) with width at most \(j\) is the maximum size of a union
of \(j\) chains. Consecutive differences give the stated shape.

To transport the height-four example to height \(4+d\), put a chain of
\(d\) new elements below the entire order. For each rank \(r\le d\)
there is a unique ideal, the first \(r\) elements of the chain. Every
ideal of larger rank contains the chain, and deleting it leaves an
ideal of rank \(r-d\). Hence flags of given ranks correspond bijectively
to flags of the original order after discarding ranks at most \(d\)
and subtracting \(d\) from the remaining ranks. The lower-rank counts
continue to agree, and the displayed four-rank difference persists
after shifting its four ranks by \(d\). For each \(j\ge1\), a union
of at most \(j\) chains gains at most \(d\) elements. One can attain
this increase by adjoining the new chain to a chain in a maximizing
union. Thus only the first Greene part increases. Taking \(d=h-4\)
gives the asserted lower bound at every \(h\ge4\).

More generally, $d(h+1)\ge d(h)$ for $h\ge3$, allowing infinity.
Adjoining a new least element preserves nonisomorphism, since deleting
that unique minimum recovers the old order. The flag correspondence above
preserves every agreement through a specified depth, including agreement
of the full vector. The two residual height-three pairs in the following
section also witness $d(3)\ge3$.

\section{Interpreting the earlier exhaustive comparisons}

At height three the census contains \(143{,}069\) classes. The evaluation
at \((1,2,4)\), followed on its ties by \((2,3,5,7)\), leaves just two
pairs. These evaluations use at most four variables. The two pairs
are distinguished by flags at \((1,3,7)\), with counts \(705\) and
\(706\), and at \((1,3,8)\), with counts \(533\) and \(534\),
respectively. These last checks matter here because the final weighted
evaluation in the original cutoff paper used five variables. Replacing
that last evaluation by the two explicit flags gives the three-rank
upper bound. The support includes the predecessor masks of all four
orders and verifies both counts directly.

At heights four, five and six the same first two evaluations leave
\(81\), \(813\) and \(4563\) pairs, respectively. On these pairs the
corresponding final evaluations at \((3,5,7,11,13)\), \((2,3,5,7,11)\)
and \((1,2,3,5,11)\) leave zero ties. Thus the earlier complete
comparisons use at most five variables on every pair. These calculations corroborate the height-four through height-six upper bounds independently of the monotonicity deduction from height seven. They retain the assurance limits of the respective papers.

The earlier height-three and height-four runs used arbitrary-precision
Python values with unsigned 64-bit replay, and the height-five and
height-six kernels used checked unsigned 64-bit arithmetic. At the
respective largest palettes the unrestricted estimates are $39^{11}$,
$39^{12}$, $28^{13}$ and $22^{14}$, all below $2^{64}$. Claude's RP1
review reports reproducing the counts and tie cascades through height
five and the class count at height six. Its enumeration shares the
mathematical reduction. The later height-six comparisons use the
companion paper's existing verification.

\section{Coverage of the height-seven census}
\label{sec:hseven-coverage}
A width-seven order has a unique maximum antichain $A$ for which the
ideal generated by $A$ contains every maximum antichain
(Liu--Weselcouch, Lemma~4.10). To see the construction, partition the
order into seven chains by Dilworth's theorem. Each maximum antichain
meets each chain once. The componentwise higher of two such selections
is again an antichain. Indeed, if its selected entry on chain $i$ were
below that on chain $j$, use the original selection containing the entry
on $j$. Its entry on $i$ is at or below the selected entry on $i$,
a contradiction. Taking successive maxima gives the required $A$.
Its defining property makes it intrinsic.

To describe the possible orders, fix an eight-point poset $C$ with
a marked ideal $L$ and put $U=C\setminus L$. A type is a pair
$(D,E)$ consisting of an ideal $D$ of $C$ contained in $L$ and a
filter $E$ of $C$ contained in $U$, with $d<e$ for every $d\in D$
and $e\in E$. From a multiset of seven types, adjoin seven pairwise
incomparable vertices $A$, giving each its specified predecessors $D$
and successors $E$ in the core. The ideal and filter conditions enforce
transitivity along the core. A path through one new vertex respects
the existing core order since $D<E$. A path from one new vertex to
another would put an element of $U$ below an element of $L$, which
the ideal property excludes.

\begin{proposition}\label{prop:marked-core}
For each nonempty antichain $S$ of $C$, let $m(S)$ be the number of
types, counted with multiplicity, whose $D\cup E$ misses $S$.
The construction gives a width-seven order with uppermost maximum
antichain $A$ and with lower core $L$ exactly when
\begin{equation}\label{eq:uppermost-width}
 |S|+m(S)\leq 7-\mathbf{1}_{S\cap U\ne\varnothing}
 \qquad\text{for every such }S.
\end{equation}
Up to isomorphism, all width-seven orders on fifteen vertices occur
once by taking one representative of each marked-core isomorphism
class and, within it, one representative per orbit of admissible multisets under
$\operatorname{Aut}(C,L)$.
\end{proposition}

\begin{proof}
Start with a width-seven order and its uppermost maximum antichain $A$.
Every other vertex is comparable with some element of $A$ by maximality.
A vertex cannot lie above one element of $A$ and below another. Deleting
$A$ therefore leaves an intrinsic lower ideal $L$ and an upper filter $U$;
the predecessors and successors of each deleted vertex give a type.
For a fixed core antichain $S$, the largest antichain with core
intersection $S$ consists of $S$ together with every new vertex
incomparable with $S$. All these vertices can be included simultaneously
because they lie in $A$. This gives size $|S|+m(S)$. Width bounds it
by seven. If $S$ meets $U$, this antichain extends outside the ideal
generated by $A$, so its size is at most six. This proves necessity.

Conversely, suppose the type multiset satisfies \eqref{eq:uppermost-width}.
The same size calculation bounds every antichain meeting the core, and
the seven new vertices themselves form an antichain. Every point
$x\in L$ has $m(\{x\})\leq6$, hence occurs below at least one new vertex.
Every point $x\in U$ has $m(\{x\})\leq5$, hence occurs above at least
two. Accordingly the ideal generated by $A$ is exactly $L\cup A$.
Every maximum antichain lies in this ideal by the strict bound on sets
meeting $U$. Thus $A$ is the uppermost maximum antichain.

An isomorphism carries this intrinsic $A$ to its counterpart, so it
induces an isomorphism of marked cores. In particular distinct marked
core classes cannot produce isomorphic orders. Conversely, a marked-core
isomorphism carrying one multiset to the other extends to the whole
order by matching the new vertices of each corresponding type. Repeated
types simply give several choices for that matching. To select an orbit
representative, encode $D\cup E$ as a bit mask in the fixed core order.
Sort the seven masks and retain the lexicographically least sorted list
under all marked-core automorphisms. Equal minimal lists describe the
same multiset. This establishes the claimed bijection.
\end{proof}

In its RP1 review, Claude reported a test of the underlying construction
at every width on at most nine vertices, comparing orbit counts to a
separate enumeration of unmarked orders. The reported counts agreed
in every case. This finite check complements the two directions of
Proposition~\ref{prop:marked-core}.

A chain meets an antichain at most once, so deleting $A$ from a target
order leaves a core of height six or seven. Among the constructed orders
of width seven retain those of height seven having no disjoint chains
of sizes $7+3$, $6+4$ or $5+5$. To justify this last test, outside a
seven-chain there are eight points, two of them comparable by width.
Hence two chains can cover nine points. Any union of at least ten points
by two chains can be trimmed to ten points on two disjoint chains of
one of the three forbidden splits. The first two Greene parts are
therefore $7,2$. Width seven forces five further positive parts
totalling six, hence $2,1,1,1,1$. The converse follows from the chain
maxima of the target shape.

A forbidden ten-point union uses \emph{all eight core points} and
\emph{two distinct vertices of $A$}: each chain contains at most one
vertex of $A$, and eight points are available outside $A$. Removing
those two vertices leaves complementary core chains of sizes $6+2$,
$5+3$ or $4+4$. Conversely, if two distinct occurrences of attachment
types extend the respective core chains, they give the forbidden union.
The two occurrences may have equal types. This equivalence explains why
the primary search can test pairs of masks on the small core.

The core inventory was generated both by growing all orders through
size eight and by adjoining at most two vertices to a longest chain.
In the latter construction, each additional vertex sees an initial
and a final interval of that chain. All choices of intervals and all
three possible relations between two additional vertices are tried.
Closure, the height test and canonical relabeling remove excess
descriptions. The two lists agree on 384 cores up to isomorphism
and on 5,749 cores with a marked lower ideal. All 256 possible masks
on each marked core were compared with literal transitive closure.
After the individual height tests, the seven-type multisets occupied
98,994,849,088 positions. Their lexicographic ranks partitioned into
60,262 disjoint prefixes whose endpoints were checked independently.

The two traversals share the inventory, core normalizations and
stabilizers, legal masks, uppermost-antichain inequalities and prefix
plan. The primary traversal uses the height-safe mask list and the
complementary-chain test. On each scheduled prefix its replay uses the
legal masks, assembles the fifteen-point relation, and tests height
and disjoint chains directly. It compares each accepted relation to
its source row. Claude's RP1 review reports a separate generation
with nauty-based marked cores, stabilizers and types, which matched
the two cohort counts on every marked core.

The census keeps separate streams for orders with and without
a nontrivial ordinal-sum decomposition, allowing the two traversals
to compare their classifications. Both streams enter the global sort.
The stream called \texttt{discarded} inside the coverage kernels holds
the $1{,}630{,}372{,}995$ ordinally decomposable orders. The other
holds $4{,}930{,}561{,}707$ orders. Their union includes comparisons
across ordinal decompositions, marked cores and prefix boundaries.

\section{The global comparison at height seven}
Give each accepted class a unique integer ID. Evaluate every class at $(1,2,4)$, sorting across all marked cores and both ordinal cohorts. Retain every member of each group of size at least two. Repeat on those IDs at $(2,3,5,7)$ and then $(1,2,3,5,7)$, sorting by the entire tuple of evaluations already computed. Two equal flag vectors through depth four must travel together through every pass. For each group of $g\ge2$ classes with the same cumulative key we count $g$ tied classes and $\binom{g}{2}$ tied pairs. The first pass has 1,080,175,270 such groups, of maximum size 37, including 1,454,791,591 pairs drawn from different marked cores. Every second-pass group consists of two classes from the same core.
\begin{center}
\begin{tabular}{rrrr}
\toprule Colors & Classes compared & Tied classes & Tied pairs\\\midrule
3&6,560,934,702&2,432,406,248&1,693,763,361\\
4&2,432,406,248&36,684&18,342\\
5&36,684&0&0\\\bottomrule
\end{tabular}
\end{center}
The primary evaluation fixes colors on the core and sums independently over allowed colors on the incomparable attached elements. A second calculation grows an ideal by successive color fibres on the assembled order. All weights are nonnegative and the largest sum of weights is 18. Even the sum over all maps is bounded by $18^{15}<2^{64}$.
Independent scans checked group membership across sort boundaries and preserved earlier coordinates. The final readback traced each of the 36,684 values back to its original relation and recalculated it. Thus the verified comparison supplies $d(7)\le4$ under the coverage argument. The compact supplement supplies the relations for all 36,684 surviving IDs. A reader can recompute all three coordinates on each relation. The completeness of the first two global sorts still depends on the full computation described above. By monotonicity, $d(h)\le d(7)$ for $4\le h\le6$. Thus the height-seven calculation supplies the candidate upper bound of four throughout this range. The reverse inequalities follow separately from the explicit twelve-point witness and its lift in Section~3. Height three uses its own upper bound in Section~4.
\section{The height-seven cutoff}

\textbf{Corollary (computational candidate).} Among naturally labelled posets of Greene shape
\((7,2,2,1^k)\), the weak \(P\)-partition series distinguishes every
isomorphism class exactly when \(0\le k\le4\).

The uniqueness assertion for \(k\le4\) uses the exhaustive height-seven upper bound. The collisions for \(k\ge5\) follow from the explicit pair below and isolate padding.

\emph{Proof.} Write \(a_j(P)\) for the maximum size of a union of at most
\(j\) chains, with \(a_0(P)=0\). Adjoining one isolated element \(e\)
gives
\[
a_j(P\sqcup\{e\})=\max\{a_j(P),\,1+a_{j-1}(P)\}\qquad (j\ge1).
\]
Indeed, any chain containing \(e\) consists of that element alone,
and both maxima in the formula are attainable. While the successive
differences of the original maxima are positive, each is at least one,
so the formula preserves those maxima. At the next index the maximum
increases to \(|P|+1\) and stays there. Thus the shape gains a final part
of size one. Disjoint union with \(e\) multiplies the weak series by
\(\sum_{i\ge1}x_i\), since the colour of \(e\) is unrestricted. Adding
the same number of isolated elements also reflects isomorphism. An order
isomorphism matches the nonisolated parts and the total numbers of
isolated elements, from which the original numbers are recovered.

At \(k=4\), equality of the full series gives equality of all its
ideal-flag coefficients, which distinguish the orders by the height-seven
bound. A pair at \(k<4\) with equal series would still have equal series
after adding \(4-k\) isolates on each side. The preceding observations
therefore give uniqueness for all \(k\le4\).

For \(k=5\), number the vertices from zero and give vertex \(v\) the
strict predecessor set encoded by entry \(v\), using bit \(u\) for vertex
\(u\). Two examples are
\[
\begin{split}
P={}&(0,1,3,7,15,15,15,15,31,31,31,31,15,7487,7391,991),\\
Q={}&(0,1,3,7,15,15,31,31,31,15,31,15,15,7583,7295,959).
\end{split}
\]
In each order there is a unique point with four strict predecessors and
one strict successor. That successor has ten strict predecessors in
\(P\) and nine in \(Q\), proving nonisomorphism. The support checker
computes the width of every induced subset. The largest subset of width
at most \(j\) has size \(a_j\) by Dilworth's theorem, yielding successive
differences \((7,2,2,1,1,1,1,1)\) for each order. To check series equality
it enumerates all \(746{,}316\) linear extensions of each order and
compares all \(2^{15}\) descent-set multiplicities. For every subset
\(S\) of the fifteen internal ranks it also sums the multiplicities at
subsets of \(S\). This is the flag count at \(S\), since sorting each
successive ideal difference by its natural labels gives the unique
extension having descents only at the cuts. These counts agree throughout.
Adding \(k-5\) common isolates now proves existence for every \(k\ge5\).
\hfill\(\square\)

\section{Scope and further questions}
Four internal ranks suffice for heights four through seven. The persistent lower-bound pair constrains any extension to larger heights. Whether four ranks suffice at height eight or uniformly remains open. A finite reduction for equality of the full series \cite{short} does not by itself transfer equality of its truncations.
\section*{Verification and reproducibility}
The author's own \emph{AI Assisted Mathematical Research Public Release Standard} (AIM-R), version 2.6, editorial edition 2 \cite{aim}, classifies Theorem~\ref{thm:main} and its height-seven cutoff corollary as computational candidates. The supplement for this version (\doi{10.5281/zenodo.24477233}), \nolinkurl{Ideal_flags_V1_support.zip}, contains explicit predecessor relations, executable checks, sources and comparison records. Its \nolinkurl{README.md} gives the replay commands, and \nolinkurl{CONTROL_SHEET.md} records the evidence and its limits. The Verification and Reproducibility Report is at \nolinkurl{report/Verification_report.pdf} within the ZIP.
\section*{AI assistance and actual human assessment}
Robert Barritz directed the research and is responsible for release and corrections. Codex developed the mathematics and software and drafted the paper. Claude and ChatGPT provided adversarial reviews of earlier drafts.
\section*{Rights and corrections}
Original material is offered under CC0 1.0 Universal. Cited works retain their applicable rights. Readers may identify the version and affected statement at \url{https://tally.so/r/XxVr7O}. Substantive corrections will be linked to the affected edition.

\end{document}